\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace,booktabs}

\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperAuthor}{Márton Hraboczki}
\date{January 1, 2027}

\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 8pt
  \ifdefempty{\PaperAuthor}{}{{\large\PaperAuthor\par}\vskip 3pt}%
  \ifx\@date\@empty\else{\normalsize\@date\par}\fi
  \endgroup\vskip 7pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14}{17}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{12}{15}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent\AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\Fin}{\mathsf F}
\newcommand{\G}{\mathsf G}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\Ac}{\mathcal A}
\newcommand{\bsc}{\mathfrak c}
\newcommand{\sm}{\wedge}
\newcommand{\bb}{\mathcal B}
\newcommand{\nat}{\mathbb N}
\newcommand{\col}{\operatorname*{colim}}
\newcommand{\iin}{\iota}
\newcommand{\eq}{\simeq}
\newcommand{\Tt}{\mathbb T}
\newcommand{\cD}{\mathbb D}
\newcommand{\wed}[2]{#1^{(#2)}}
\newcommand{\PP}{\mathcal P}

\hypersetup{pdftitle={Counterexamples to the conjectures of Hovey and Hovey-Palmieri on Bousfield classes},pdfauthor={\PaperAuthor},pdfdisplaydoctitle=true}
\begin{document}
\title{Counterexamples to the conjectures of Hovey\\[2pt]
and Hovey--Palmieri on Bousfield classes}
\maketitle
\markboth{Cohomological Bousfield classes}{Two telescopes and a linear test}
\begin{summarytext}
For each prime we construct two countable $p$-local spectra with
the same smash acyclics and different principal localizing
subcategories. A cohomology theory vanishes on one and detects the
other. This disproves the homological realization conjectures of
Hovey and of Hovey--Palmieri. The least possible size of a separating
coefficient for countable tests is the continuum.

\smallskip
Two telescopes of Brown--Peterson quotients have a common sequence
of stages. Changing from one telescope to the other recovers a
sequence modulo finite support. We use this calculation to obtain
a family of $2^\lambda$ spectra of size at most $\lambda$ with
identical smash acyclics. Every subset of this family is the
restriction of a cohomological class and also of a principal
localizing subcategory. This holds for all infinite $\lambda$ up to
the continuum and, more generally, below the first subtle cardinal
or without bound if there is none. At the continuum the resulting
$2^{2^\lambda}$ classes already outnumber all homological classes. We also show that replacing
any coefficient by an infinite wedge of copies always gives a
homological acyclic class.
\end{summarytext}
\metadata{Primary 55P42, 55P60. Secondary 55N22, 18G80, 03E55.}
{Bousfield classes, Brown--Peterson spectrum, localizing subcategories, character duality.}
\frontcontents

\section{The homological realization problem}\label{intro}
We work in $\ZFC$. For a spectrum $Z$ write
\[
  \pair{Z}=\{T:T\sm Z\simeq0\},\qquad
  \Ac(Z)=\{T:[\Sigma^jT,Z]=0\text{ for every }j\in\Z\}.
\]
A class of the first form is \emph{homological} and a class
of the second form is \emph{cohomological}. We identify both classes with their
acyclics. A localizing subcategory is a full triangulated subcategory
closed under coproducts and retracts. Both $\pair Z$ and $\Ac(Z)$ are
localizing. Write $\Loc(X)$ for the localizing subcategory generated
by $X$, and $\|X\|=\aleph_0+|\pi_*X|$ for the size of $X$.
A spectrum of size $\aleph_0$ is called countable.

Brown--Comenetz duality gives $\pair Z=\Ac(IZ)$
\cite{BC}. Hovey \cite{Hov,Cas} conjectured that every
cohomological class is homological. Hovey and Palmieri
\cite[Conjecture 9.1]{HP} conjectured the same for every localizing
subcategory.
In spectra every localizing subcategory is a tensor ideal, since
the sphere generates. A common necessary condition for either
assertion is that membership in the class in question depend only
on the smash acyclics of the source. Our first theorem violates this
condition with a single extension.

\begin{main}[Separation]\label{A}
Fix a prime $p$. There are countable $p$-local spectra $X,Y$
and a $p$-local spectrum $E$ such that
\[
       \pair X=\pair Y,\qquad X\in\Ac(E),\qquad Y\notin\Ac(E).
\]
Here $Y=A\vee U$ and $X$ occurs in a triangle
$U\to X\to A\to\Sigma U$. The coefficient satisfies
$\|E\|=\mathfrak c=2^{\aleph_0}$, the least possible size. For
any such separation of countable spectra some homotopy group of
the coefficient has cardinality at least $\mathfrak c$.
\end{main}
\begin{cor}\label{sep}
Neither $\Ac(E)$ nor $\Loc(X)$ in Theorem~\ref{A} is homological,
and $\Loc(X)\subsetneq\Loc(Y)$. The conclusions hold in spectra
and in the $p$-local stable homotopy category at every prime.
\end{cor}
\begin{proof}
For any $W$, membership of $Z$ in $\pair W$ is equivalent to
$W\in\pair Z$ by symmetry. Thus no such class distinguishes
$X$ and $Y$. We have $\Loc(X)\subseteq\Ac(E)$, so $\Loc(X)$ also
distinguishes them. The triangle gives $X\in\Loc(Y)$. Finally the
$p$-local category is a full subcategory closed under coproducts,
triangles and retracts, with the same smash product on its objects.
The same reasoning applies there.
\end{proof}

Thus even the principal case of \cite[Proposition 9.2(b)]{HP}
fails. For part~(d) of that proposition the failed implication is
visible directly. We have $\pair Y=\pair X$ but $Y\notin\Loc(X)$.
The antecedents in other categories help specify the scope of the
example. Stevenson \cite[\S4]{Ste} studied the derived category of
an absolutely flat ring that is not semi-artinian. A different
example occurs among $H\mathbb F_p$-local spectra
\cite[\S6.1]{Wol}. Barthel, Castellana, Heard, Sanders and Zou
\cite[Remark 2.10, Examples 2.11--2.12 and \S\S8--9]{BCHSZ}
describe these precedents and the realization problem in localized
categories. The objects in Theorem~\ref{A} are tested against
arbitrary spectra. Failure of homological realization by itself
does not decide existence of cohomological localization
\cite{Cas,CG}.

\begin{main}[Size of the two collections]\label{B}
Let $\lambda$ be infinite. Suppose either $\lambda\le\mathfrak c$
or that no subtle cardinal is at most $\lambda$. Among spectra of
size at most $\lambda$ there are exactly $2^{2^\lambda}$ distinct
restrictions of cohomological classes and exactly $2^{2^\lambda}$
distinct restrictions of principal localizing subcategories.
For the latter count the generators can all have the same smash
acyclics. Both counts hold also at a fixed prime.
\end{main}

More precisely, there is a single family of $2^\lambda$ test
spectra of size at most $\lambda$ with identical smash acyclics
on which both collections realize every subset. The coefficients
and principal generators may be larger. In particular at $\lambda=\mathfrak c$
there are at least $2^{2^{\mathfrak c}}$ classes of each kind.
The number of homological Bousfield classes is $2^{\mathfrak c}$
by Ohkawa's upper bound \cite{Oh,DP} and P\"utzst\"uck's lower
bound \cite{Pu}. The argument up to $\mathfrak c$ requires no
large-cardinal combinatorics. In the absence of subtle cardinals
there is no set of representatives for either collection.

\begin{main}[Infinite multiplicity]\label{ma}
For every spectrum $E$ and every infinite set $J$,
\[
       \Ac\left(\bigvee_{j\in J}E\right)=\pair{\cD E},
       \quad [T,\cD E]=\Hom_{\Z}\big(\pi_0(T\sm E),\mathbb R/\Z\big).
\]
The class on the left is generated as a localizing subcategory
by its countable members. The cohomology theory represented by
the wedge and the homology theory represented by $\cD E$ have
the same equivalences and hence the same localizations, both for
spectra and for spaces.
\end{main}

In particular the coefficient in Theorem~\ref{A} retains its
nonhomological class under every nonempty finite sum of copies,
whereas every infinite sum has a homological class. This change
gives a nonzero phantom map out of $X$ whose projections onto
all the summands vanish (Corollary~\ref{phantom}).

\subsection{Plan of proof}
We adapt the nilpotent telescope construction of \cite{Pu}.
Two maps of equal degree give the same stages with different
transitions. On the homotopy of the ordinary smash product of
two stages the two diagonal transitions vanish and the mixed
ones agree. Section~\ref{extension} uses these identities to
compute a change of telescope on an extension. Section~\ref{represent}
turns that computation into a linear test by Brown representability
and proves Theorem~\ref{A}. Section~\ref{many} proves the cardinal
bound through the continuum. Section~\ref{encode} extends it by
encoding families of operators. The proof of Theorem~\ref{ma} in
Section~\ref{wedge} is independent of the telescope construction.

\section{Two telescopes with common stages}\label{tel}
Fix a prime $p$ and put $k=\mathbb F_p$. We use spectra $T_n$ for $n\ge0$, with two sequences of
maps
\[
       a_n,b_n:T_{n-1}\longrightarrow T_n \qquad(n\ge1).
\]
Write $A$ for the homotopy colimit along $a$ and $U$ for that along
$b$. The structure maps will be denoted $i_n:T_n\to A$ and
$j_n:T_n\to U$. For $m\le n$ let $a_{m,n},b_{m,n}:T_m\to T_n$
be the transitions, with identity at equality.

\begin{prop}[Common stages]\label{pair}
The $T_n$ can be chosen countable and killed by $p$, with the
following properties on $\pi_*(T_{n-1}\sm T_{n-1})$ in every degree.
\begin{align}
 (a_n\sm a_n)_*&=(b_n\sm b_n)_*=0,\label{squares}\\
 (a_n\sm b_n)_*&=(b_n\sm a_n)_* .\label{cross}
\end{align}
Writing
\[
  G_*=\col_{n}\pi_*(T_n\sm T_n)
       \quad\text{along the common maps in \eqref{cross}},
\]
we have $G_0\ne0$. In particular
\begin{equation}\label{pairout}
 A\sm A\eq0,\quad U\sm U\eq0,\quad
 \pi_*(A\sm U)=G_*=\pi_*(U\sm A).
\end{equation}
The two identifications with $G_*$ use the same order of the two
factors at the common stages.
\end{prop}

\subsection{The coefficient ring and its two units}
Use $\BP$ at the prime $p$, with
\[
  P=\pi_*\BP=\Z_{(p)}[v_1,v_2,\ldots],\qquad |v_i|=2(p^i-1).
\]
In $\Gamma=\pi_*(\BP\sm\BP)$ write $\eta_L,\eta_R$ for the two
units. The congruence we need is
\begin{equation}\label{units}
 \eta_R(v_i)-\eta_L(v_i)
        \in (p,\eta_L(v_1),\ldots,\eta_L(v_{i-1}))\Gamma
\end{equation}
by the Brown--Peterson Hopf algebroid formulas
\cite{Land}, \cite[Theorem 4.3.2]{Rav}, \cite[Recollection 2.1]{Pu}. We use $\BP$ as an $\mathbb E_4$ ring \cite[Theorem 1.1]{BM}.
By \cite[Theorem A]{HW}, for a sequence of positive integers $h_j$
there is an associative unital algebra $K$ in $\BP$-modules given by
the iterated quotient
\[
 K=\BP/(p,v_1^{h_1},v_2^{h_2},\ldots),\qquad
 \pi_*K=P/J,\quad J=(p,v_j^{h_j}:j\ge1).
\]
The coefficient calculation follows from regularity, taking the
filtered colimit of the finite quotients. In particular $p$ kills
the identity of $K$ by the unit and multiplication. Indeed the
unit is nonzero, since $K$ is nonzero. Any nonzero element of
$\pi_0 K$ generates the cyclic graded $P$-module $\pi_*K$.
Choosing the unit as generator thus identifies $\pi_* K$ with $P/J$
as a ring as well as a module.

The group $\pi_*(K\sm K)$ is a $\Gamma$-module, with the two
$\BP$-actions on the two factors. Both $\eta_L(J)$ and $\eta_R(J)$
act by zero. Indeed a scalar of $\BP$ mapping to zero in $\pi_*K$
acts trivially on $K$ by the unit and multiplication of the
$\BP$-algebra. More explicitly, its action factors through left
multiplication by its image in $K$. This also proves the assertion
after smashing with another spectrum. Thus for checking actions we may
compute in
\[
                \Gamma/(\eta_L(J),\eta_R(J)).
\]
We use neither invariance of $J$ nor an identification of this quotient
with $\pi_*(K\sm K)$. This distinction avoids any collapse assertion
about a K\"unneth spectral sequence.

\subsection{Blocks of three generators}
For block $n\ge1$ put $i=3n-2$, $z=p^i$, and choose $t=t_n$
a power of $p$ at least as large as every $h_j$ already assigned
for $j<i$. Start with $t_1=1$. Put $b=p(p+1)z$, $c=(p+1)z-1$.
Define
\begin{align}
 (h_i,h_{i+1},h_{i+2})&=(2t,(b+1)t,(c+1)t),\label{powers}\\
 x_n&=v_i^t v_{i+2}^{ct},&
 y_n&=v_{i+1}^{bt}.\label{elements}
\end{align}
The degrees coincide by the identity
\[
           (z-1)+c(p^2z-1)=b(pz-1).
\]
In each block $x_ny_n$ uses powers strictly below the three
truncations. Thus $\prod_{j=1}^n x_jy_j\ne0$ in $\pi_*K$ for
every $n$.

\begin{lem}\label{actions}
With subscripts $L,R$ denoting the unit maps into the above quotient
of $\Gamma$, and $x=x_n,y=y_n$, one has
\[
          x_L x_R=0,\quad y_L y_R=0,\qquad
          x_L y_R=y_L x_R=(xy)_L.
\]
\end{lem}
\begin{proof}
Raising \eqref{units} to the power $t$ in characteristic $p$ kills
all terms involving generators of index $<i$. Thus
$(v_i^t)_R=(v_i^t)_L$. Both $x_L$ and $x_R$ contain this factor,
whose square vanishes. For $v_{i+1}$ use $pt$, which kills
$v_i$ as well since $pt\ge 2t$. Since $pt$ divides $bt$, we get $y_R=y_L$.
The square is zero since $2b\ge b+1$.

For $v_{i+2}$ the difference of the two $t$th powers lies in the
ideal generated by $(v_i^t)_L$ and $(v_{i+1}^t)_L$. The same is true
after taking the $c$th power of each of these two $t$th powers.
Multiplication by $(v_i^t)_L y_L$ kills the ideal, by \eqref{powers}.
This gives the mixed identity. In particular no equality of $x_L$
and $x_R$ alone is required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pair}]
Let $d_n=\sum_{j=1}^n |x_j|$ with $d_0=0$. Take
\[
 T_n=\Sigma^{-d_n}K,\qquad a_n=x_n\cdot(-),\qquad b_n=y_n\cdot(-)
\]
with the indicated shifts. The spectra are countable. The two
smash transitions on homotopy are computed by the actions in
Lemma~\ref{actions}, with no signs since all shifts are even.
This proves \eqref{squares} and \eqref{cross}.

For nonvanishing follow the unit class of $K\sm K$ from stage zero.
Its image at stage $n$ maps under the shifted multiplication
$K\sm K\to K$ to $\prod_{j=1}^n x_jy_j$ in degree $2d_n$.
These elements are nonzero, so the class survives in $G_0$.
Finally the diagonal is cofinal in $\nat\times\nat$ and smash
commutes with homotopy colimits in each variable. Taking homotopy
groups gives \eqref{pairout}.
\end{proof}

\begin{rem}[The first block]
At $p=2,i=1,t=1$ the powers are $2,13,6$ and the maps use $v_1v_3^5$
and $v_2^{12}$, both of degree $72$. The error in moving $v_3$
across the two units belongs to $(v_1,v_2)$ modulo $2$.
The product $v_1v_2^{12}$ annihilates this error in the truncated
ring. This is the role of the extra generator in a block.
\end{rem}

\section{An extension and a change of telescope}\label{extension}

For a vector space $V$ over $k$ with a chosen basis, write $V[Z]$
for the wedge of copies of $Z$ indexed by the basis. We will apply
a linear map to the wedge index only for spectra killed by $p$.
Each basis vector maps to a finite sum, defining a map of wedges
by the corresponding sums of identity maps. For these $Z$ this
construction is functorial in the homotopy category and on homotopy
groups it gives the usual tensor product over $k$. We do not assume
that $Z$ is an Eilenberg--Mac Lane module.

Fix two based $k$-vector spaces $L,V$ and arbitrary linear maps
\[
                 r_n:L\longrightarrow V \qquad(n\ge0).
\]
They may be of any set size. Put $D=\bigvee_{n\ge0} L[T_n]$ with
inclusions $e_n$, and define a map
\[
 d:D\longrightarrow D\vee V[U],\qquad
 d e_n=e_n-e_{n+1}L[a_{n+1}]
             -\iin\,V[j_n]\,r_n[T_n],
\]
where $\iin$ includes the last wedge summand. Let
$X(r)=\operatorname{cofib}(d)$ and denote the resulting maps by
$h_n:L[T_n]\to X(r)$ and $s:V[U]\to X(r)$. Thus
\begin{equation}\label{splice}
 h_m=h_{m+1}L[a_{m+1}]+s V[j_m]r_m[T_m]\qquad (m\ge0).
\end{equation}
All these equations are in the stable homotopy category. Projection
to $D$ gives the ordinary telescope differential. Taking cofibres
yields a triangle
\begin{equation}\label{extensiontriangle}
 V[U]\xrightarrow{s}X(r)\xrightarrow{\pi} L[A]
               \xrightarrow{\partial}\Sigma V[U],
              \qquad \pi h_m=L[i_m].
\end{equation}
Indeed this is the cofibre sequence for the composite of $d$ with
the projection, rotated once.

\begin{lem}[Smash acyclics]\label{bous}
For every spectrum $Z$ the map $\partial\sm Z$ induces zero on all
homotopy groups. If $L,V$ are both nonzero, then
\[
              \pair{X(r)}=\pair{A\vee U}.
\]
\end{lem}
\begin{proof}
Every class of $\pi_*(L[A]\sm Z)$ comes from some $L[T_m]\sm Z$.
It lifts through $h_m\sm Z$. Exactness gives the first assertion and
short exact sequences
\[
 0\to\pi_*(V[U]\sm Z)\to\pi_*(X(r)\sm Z)\to
       \pi_*(L[A]\sm Z)\to0.
\]
Since both wedges are nonempty, vanishing of the middle is equivalent
to vanishing after smashing $Z$ with both $A$ and $U$.
\end{proof}

For $Z=U$ the map $\pi\sm U$ is an equivalence, and for $Z=A$ the
map $s\sm A$ is an equivalence. With $G_*$ as above these give
identifications
\begin{equation}\label{Gident}
 \pi_*(X(r)\sm U)\cong L\otimes_k G_*,
 \qquad
 \pi_*(X(r)\sm A)\cong V\otimes_k G_* .
\end{equation}

\subsection{A natural map to sequences modulo finite support}
For a vector space $W$ put $\bb(W)=W^\omega/W^{(\omega)}$.
For any spectrum $Z$ and any $q\in\Z$ define
\begin{equation}\label{asym}
 \Delta_Z:\pi_q(Z\sm U)\longrightarrow \bb(\pi_q(Z\sm A)).
\end{equation}
Given a class $u$ represented by $w\in\pi_q(Z\sm T_m)$,
take, for $n\ge m$, the classes
\[
                  (1_Z\sm i_n b_{m,n})_*w .
\]
Fill the preceding entries by zero and take the class modulo finite
support. Two representatives agree at some later $b$-stage and
therefore give equal tails. This proves well-definedness, additivity
and naturality. The groups are $k$-vector spaces because multiplication
by $p$ is zero on each smashed stage. The construction also commutes
with suspension.

\begin{prop}[The calculation on the extension]\label{diagonal}
Under \eqref{Gident}, for $\ell\in L$ and $w\in G_q$ we have
\begin{equation}\label{result}
       \boxed{\quad \Delta_{X(r)}(\ell\otimes w)
                 =[(r_n(\ell)\otimes w)_{n\ge0}].\quad}
\end{equation}
\end{prop}
\begin{proof}
Represent $w$ by $w_m\in\pi_q(T_m\sm T_m)$.
A representative for $\ell\otimes w$ at the second-variable
$b$-stage $m$ is $(h_m\sm 1)_*(\ell\otimes w_m)$ by
$\pi h_m=L[i_m]$. At position $n\ge m$ of \eqref{asym} we must
therefore compute
\[
             (h_m\sm i_n b_{m,n})_*(\ell\otimes w_m).
\]
Expand \eqref{splice} from $m$ through $n$ inclusive. We examine all
terms with the factors in their original order.

\step{The remaining $h_{n+1}$ term}
The transitions on the two copies of $T_m$ are
$a_{m,n+1}$ and $a_{n+1} b_{m,n}$, using $i_n=i_{n+1}a_{n+1}$.
The last step is $a_{n+1}\sm a_{n+1}$ and kills the class by
\eqref{squares}.

\step{The $s$ terms of indices $m\le r<n$}
Here the transitions before applying the structure maps are
$b_{r,n}a_{m,r}$ and $b_{m,n}$, since $j_r=j_n b_{r,n}$.
At step $r+1$ the transition is $b_{r+1}\sm b_{r+1}$. These
terms also vanish by \eqref{squares}.

\step{The $s$ term of index $n$}
This term has coefficient $r_n(\ell)$ and transition
$a_{m,n}\sm b_{m,n}$, followed by $j_n\sm i_n$ and $s\sm A$.
By \eqref{cross} it represents exactly $w$ in the second
identification of \eqref{Gident}. This gives $r_n(\ell)\otimes w$
for every $n\ge m$ and proves \eqref{result}.
\end{proof}

\section{Representing the test}\label{represent}

Let $W,W'$ be arbitrary $k$-vector spaces and let
$\theta:\bb(W)\to W'$ be linear. By Brown representability
\cite{Bro,BC}, we have representing spectra for the functors
\[
 [Z,D_W A]=\Hom_k(\pi_0(Z\sm A),W),\qquad
 [Z,D_{W'} U]=\Hom_k(\pi_0(Z\sm U),W').
\]
Indeed the homology groups in all degrees are vector spaces over $k$,
linear dualization into a vector space is exact, and coproducts go to
products. No topology on the vector spaces is being used.

For each $Z$ send $\varphi:\pi_0(Z\sm A)\to W$ to
\begin{equation}\label{theta}
     \pi_0(Z\sm U)\xrightarrow{\Delta_Z}\bb(\pi_0(Z\sm A))
           \xrightarrow{\bb(\varphi)}\bb(W)\xrightarrow{\theta} W'.
\end{equation}
This is natural in $Z$, so Yoneda gives a map of spectra
$D_W A\to D_{W'} U$ in the stable homotopy category. Define
\begin{equation}\label{testE}
         E_\theta=\operatorname{fib}(D_W A\longrightarrow D_{W'} U).
\end{equation}
Both representing spectra are $p$-local. Their homotopy
groups are $k$-vector spaces, as is seen by taking spheres for $Z$.
Consequently their fibre is $p$-local too. The map on all shifts is
given by the same construction. In particular
$Z\in\Ac(E_\theta)$ if and only if \eqref{theta} is an isomorphism as
a map of the two Hom groups in every degree. Existence of this map
requires no lift of $\Delta$ to a morphism $U\to A$.

\begin{thm}[Linear test]\label{lin}
For the spectrum $X(r)$ of Section~\ref{extension} one has
\[
 X(r)\in\Ac(E_\theta)\quad\Longleftrightarrow\quad
 \left\{
 \begin{aligned}
 \Hom_k(V,W)&\longrightarrow\Hom_k(L,W')\\
 x&\longmapsto
     \left(\ell\mapsto\theta([(x(r_n\ell))_n])\right)
 \end{aligned}
 \right.
 \quad\text{is bijective.}
\]
\end{thm}
\begin{proof}
In degree $q$ formula \eqref{result} identifies the map on Hom
groups with $\Hom_k(G_q,-)$ applied to the displayed linear map.
Indeed evaluate a functional on $V\otimes G_q$ at each $w\in G_q$
and use \eqref{theta}. If the linear map is bijective all these maps
are bijective. Conversely $G_0\ne0$, so $\Hom_k(G_0,-)$ detects
isomorphisms, as $k$ is a summand of $G_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Take $L=V=W=W'=k$, $r_n=\id_k$ for all $n$, $X=X(r)$ and $Y=A\vee U$.
Extend the functional on constant sequences sending $[(c,c,\ldots)]$
to $c$ to a linear functional $\theta:\bb(k)\to k$. Such an extension
exists by choosing a basis, since no nonzero constant sequence has
finite support. A concrete choice is evaluation along a free ultrafilter on
$\omega$, since the field is finite. The ultrafilter contains exactly one
fibre of each sequence, and intersecting the chosen fibres for
two sequences proves additivity and linearity. The map of Theorem~\ref{lin}
is the identity.
Thus $X\in\Ac(E_\theta)$.

For $Z=U$, the source Hom group of the transformation in degree zero
is $\Hom_k(G_0,k)\ne0$ and its target is zero since $U\sm U\eq0$.
Hence $U\notin\Ac(E_\theta)$, so neither is $Y$. Lemma~\ref{bous}
gives $\pair X=\pair Y$. Countability of $X,Y$ follows from the
countable wedges and triangles used to define them. The homotopy
groups of both representing spectra in \eqref{testE} are duals of
countable vector spaces. This gives the upper bound on $E=E_\theta$. The matching lower
bound follows from Proposition~\ref{threshold} below.
\end{proof}

\begin{prop}[Sharpness for countable tests]\label{threshold}
Suppose $X,Y$ are countable, $\pair X=\pair Y$, and their
membership in $\Ac(E)$ differs. Then $|\pi_j E|\ge\bsc$ for
some integer $j$. Thus the bound in Theorem~\ref{A} is exact.
\end{prop}
\begin{proof}
Assume that all the groups have cardinality $<\bsc$. For any
finite spectrum $F$, every group $[F,\Sigma^m E]$ also has size
$<\bsc$, by finite cell induction and retracts. Let $D E$ be
the character dual represented by
\[
       [Z,D E]=\Hom_{\Z}(\pi_0(Z\sm E),\mathbb R/\Z).
\]
We show that on countable spectra $Z$ acyclicity for $E$ agrees
with $Z\sm D E=0$. A countable spectrum is a sequential homotopy
colimit of finite spectra $Z_n$, using a countable cell model and
exhausting it by finite subcomplexes. Such a model can be built
by repeatedly mapping a countable wedge of spheres onto the
homotopy groups and attaching countably many cells to kill the
kernel. At each step the groups of the current stage are countable
and each attaching map has finite support by compactness.

Fix $m$ and write $G_n=[Z_n,\Sigma^m E]$. If $Z$ is acyclic,
the inverse limit and the first derived limit of this tower are
both zero by the Milnor sequences for all shifts. The images
in any $G_i$ stabilize. Otherwise, write $f_{ij}:G_j\to G_i$
for the transitions and choose strictly increasing $n_j\ge i$
and $a_j\in G_{n_j}$ such that
\[
       f_{i,n_j}(a_j)\notin\operatorname{im} f_{i,n_{j+1}}.
\]
For each binary sequence $\epsilon$, solve
$x_n-f_{n,n+1}x_{n+1}=b_n$ with $b_{n_j}=\epsilon_j a_j$
and zero elsewhere, using vanishing of the first derived limit.
The resulting $x_i$ are all distinct, by reducing at the first
difference $j$ modulo $\operatorname{im} f_{i,n_{j+1}}$.
This contradicts $|G_i|<\bsc$. The stable images map onto one
another and therefore vanish since the limit does. In particular
for each $i$ some $f_{ij}$ is zero.

By finite duality $\pi_m(Z_i\sm D E)$ is the character group
of $G_i$, so its direct limit vanishes. Conversely if these
direct limits vanish, every character of $G_i$ annihilates
some $\operatorname{im}f_{ij}$. These annihilators are an
increasing countable closed cover of the compact character group
with its pointwise topology. By Baire one has interior, hence
is open of finite index. A later one contains representatives
for all its cosets and is the whole group. Characters separate
points, so some $f_{ij}$ is zero for each $i$. Such a tower has
zero limit and zero first derived limit, as is also seen by
summing successive images of inhomogeneous terms, finitely at
each index. The Milnor sequences give acyclicity.
Applying this equivalence to both $X$ and $Y$ proves the assertion.
\end{proof}

\begin{rem}[What makes the test sensitive to the extension]
The boundary in \eqref{extensiontriangle} has zero effect on every
smash homology theory by Lemma~\ref{bous}. The operation in
\eqref{theta} depends on the way a representative at a finite stage
passes from one telescope to the other. Formula \eqref{result}
retains the entire tail of the extension coefficients. For instance
with $r_n=0$ the extension is split and the linear test is the zero
map. With $r_n=1$ the same test is an isomorphism. The factors
$A\sm U$ and $U\sm A$ are compared at common stages, so a symmetry
automorphism on their homotopy groups is never silently identified
with the identity.
\end{rem}

\section{Independent tests through the continuum}\label{many}
The proof of Theorem~\ref{B} has two parts. We first use the
sequence calculation directly. For any infinite $\lambda\le\bsc$
it yields $2^\lambda$ spectra $X_g$ of size at most $\lambda$
and coefficients $E_f$ indexed by the same set, with
\begin{equation}\label{incidence}
 \pair{X_g}=\pair{A\vee U},\qquad X_g\in\Ac(E_f)\iff f\ne g.
\end{equation}
The group-theoretic input is valid for every infinite $\lambda$.

\begin{lem}\label{inj}
Let $J_0$ have infinite cardinality $\lambda$. For each $f:J_0\to k$
one can choose a nonzero vector space $W_f$ of dimension $2^\lambda$
and endomorphisms $T_\alpha$ of $W_f$, $\alpha\in J_0$, such that
for every $g:J_0\to k$ the map
\begin{equation}\label{ev}
 W_f\longrightarrow W_f^{J_0},\qquad
 w\longmapsto \big((T_\alpha-g(\alpha)\id)w\big)_{\alpha\in J_0}
\end{equation}
is surjective and is injective exactly when $g\ne f$.
\end{lem}
\begin{proof}
Let $R=k\langle t_\alpha:\alpha\in J_0\rangle$ be the free associative
unital algebra. Write $k_g$ for the one-dimensional left module
on which $t_\alpha$ acts as $g(\alpha)$. There is an exact sequence
\begin{equation}\label{free}
 0\longrightarrow R^{(J_0)}
 \xrightarrow{\partial_g}R\longrightarrow k_g\longrightarrow0,
 \qquad e_\alpha\longmapsto t_\alpha-g(\alpha).
\end{equation}
Indeed, translating the generators by the scalars $g(\alpha)$ is an
automorphism. In the untranslated case every nonempty word has a
unique last letter.

Let $W_f$ be the injective hull of $k_f$ as a left $R$-module
\cite{Lam}, with $T_\alpha$ the action of $t_\alpha$.
Applying $\Hom_R(-,W_f)$ to \eqref{free} gives \eqref{ev} and its
surjectivity. Its kernel is $\Hom_R(k_g,W_f)$.
The extension $k_f\subseteq W_f$ is essential. Any nonzero image of
$k_g$ is a simple submodule, so must equal $k_f$. This happens exactly
for $g=f$.

For the size bound embed $k_f$ in $\Hom_k(R,k)$ using evaluation
at $f$. This dual of the right regular module is injective, by
adjunction to the exact forgetful functor. The embedding extends to
$W_f$ and remains monic by essentiality. Since $|R|=\lambda$, we have $|W_f|\le 2^\lambda$.
On the other hand \eqref{ev} is onto and $W_f\ne0$, giving
$|W_f|\ge 2^\lambda$. Its dimension equals its infinite cardinality
over the finite field.
\end{proof}

\begin{prop}\label{smallinc}
For every infinite $\lambda\le\bsc$ there is a family as in
\eqref{incidence} with $2^\lambda$ indices, $\|X_g\|\le\lambda$
and $\|E_f\|\le 2^\lambda$.
\end{prop}
\begin{proof}
Fix $J_0$ of size $\lambda$.
The classes of the constant sequence $1$ and some binary sequences
$(s_\alpha)_{\alpha\in J_0}$ are linearly independent in $\bb(k)$.
For example choose a continuum of infinite almost disjoint subsets
of the even numbers using the finite initial segments of binary
branches. Take $\lambda$ of their characteristic functions. The odd numbers
separate the constant sequence from every finite combination.

Use $I=k^{J_0}$, $L=k^{(J_0)}$, $V=k$. For $g\in I$ define
$X_g=X(r^g)$ by
\[
               r_n^g(e_\alpha)=s_\alpha(n)-g(\alpha).
\]
Fix $f\in I$ and take $W=W'=W_f$ as in Lemma~\ref{inj}. There is a
linear map $\theta_f:\bb(W_f)\to W_f$ satisfying
\[
  \theta_f([(w)_n])=w,\qquad
  \theta_f([(s_\alpha(n)w)_n])=T_\alpha w .
\]
Indeed for every finite subfamily, any dependence modulo finite
support with vector coefficients gives scalar dependences by applying
all linear functionals on $W_f$. Scalar independence makes all
coefficients zero. Hence the displayed rule defines a linear map on
the indicated sum, extendible to the entire vector space.

Set $E_f=E_{\theta_f}$. The linear test for $X_g$ is exactly
\eqref{ev}. This proves the incidence formula. The common homological
class is $\pair{A\vee U}$ by Lemma~\ref{bous}. The bound for $X_g$
follows from the size of the wedges, and for $E_f$ from
$(2^\lambda)^{\aleph_0}=2^\lambda$ and countability of $A,U$.
\end{proof}

\begin{lem}[Passing to subfamilies]\label{tocount}
For any infinite $\lambda$, a family as in \eqref{incidence}
of $p$-local spectra
with $|I|=2^\lambda$ indices and $\|X_g\|\le\lambda$ implies
the two sharp restriction bounds of Theorem~\ref{B} at $\lambda$.
\end{lem}
\begin{proof}
For a subset $H\subseteq I$ put
\[
          E_H=\prod_{f\in H}E_f,\qquad Z_H=\bigvee_{g\in H}X_g .
\]
We have
\[
 X_g\in\Ac(E_H)\iff g\notin H,\qquad
 X_g\in\Loc(Z_H)\iff g\in H.
\]
For the second equivalence use the retract when $g\in H$. Otherwise
$Z_H\in\Ac(E_g)$ and $X_g\notin\Ac(E_g)$. Thus both assignments
are injective on the power set of $I$. On nonempty $H$ all $Z_H$
have the same homological class, and there are still $2^{2^\lambda}$
such subsets.

For the matching upper bound, there are at most $2^\lambda$
isomorphism types of spectra of size $\le\lambda$. For example one
can build cell models with at most $\lambda$ cells by surjecting
on graded homotopy and killing kernels in countably many rounds.
At each round the groups have size at most $\lambda$ by compactness
of spheres and countability of their stable stems. Choosing up to
$\lambda$ attaching maps per round therefore gives at most
$2^\lambda$ possibilities overall. There are at most $2^{2^\lambda}$
subsets of that set of representatives.

All the spectra constructed for \eqref{incidence} are $p$-local,
as are products and wedges of them. The same count therefore
applies inside the $p$-local category.
\end{proof}

For the family just constructed and any nonempty proper $H\subset I$, neither $\Loc(Z_H)$ nor
$\Ac(E_H)$ is a homological class. In each case two of the $X_g$
with identical smash acyclics have different membership. Localization
away from the single object $Z_H$ exists by the localization theorem
for compactly generated triangulated categories \cite{Nee}. Thus
failure of homological realization occurs even among kernels of
existing localization functors.

\section{Encoding more than a continuum of operators}\label{encode}
To go beyond $\mathfrak c$ we no longer have enough sequences in
$k^\omega$. The missing operators can be simulated by auxiliary
variables. Crucially, the translation of a source system must be
chosen before its coefficient is known. The translation below uses
a list with no coherent pair, which explains the cardinal hypothesis.
Only this section is needed to pass beyond Proposition~\ref{smallinc}.

\begin{defn}[Systems of linear equations]
Let $S$ be a set of formal letters. A system over $S$ has a set $D$
of variables and a set $C$ of rows. A row is a finite $k$-linear combination of terms
$x_d$ and $t(x_d)$, with $d\in D$, $t\in S$. Interpreting each
letter as an endomorphism of a $k$-vector space $W$ gives a map
$W^D\to W^C$. To say that a system is invertible means that this
map is bijective, for all right-hand sides. Its size is
$\aleph_0+|C|+|D|$.
\end{defn}

\begin{lem}[Realizing a countable alphabet]\label{real}
A system of size $\lambda$ over a countable alphabet gives a
$p$-local spectrum of size at most $\lambda$ depending only on the
system. An interpretation of the letters on a space $W$ gives one
$p$-local coefficient testing invertibility for every such system.
When the variable and row sets are both nonempty the test spectrum
has the smash acyclics of $A\vee U$.
\end{lem}
\begin{proof}
Choose binary sequences $s_t$ for the letters, independent together
with $1$ modulo finite support, as in Proposition~\ref{smallinc}. Take
$L=k^{(C)}$ and $V=k^{(D)}$. For a row $c$, define $r_n(e_c)$ by
replacing $t(x_d)$ with $s_t(n)e_d$ and $x_d$ with $e_d$, and
combining the resulting terms with their given scalars. Use $X(r)$.
For the interpretation set $W'=W$ and prescribe $\theta$ on
constants as the identity and on $(s_t(n)w)_n$ as $t(w)$.
The extension is justified exactly as in Proposition~\ref{smallinc}.
Under the basis identifications, Theorem~\ref{lin} now gives the
interpreted system. The size estimate follows from the countability
of the telescopes and \eqref{extensiontriangle}. Finally use
Lemma~\ref{bous}.
\end{proof}

\subsection{Simultaneous projections}\label{space}
For $S$ a set, a tuple in $W^S$ has finite rank if its entries span
a finite-dimensional subspace of $W$. Write $F_S$ for the subspace
of finite-rank tuples.

\begin{lem}\label{gen}
Let $I$ be an infinite set, $\mathcal S\subseteq\PP(I)$ a nonempty
family of nonempty sets such that
\begin{equation}\label{diff}
             S\setminus S'\text{ is infinite whenever }
                            S\ne S'\text{ in }\mathcal S .
\end{equation}
Let $\dim W=\chi$ be infinite with
$|I|,|\mathcal S|\le\chi$ and $\chi^{|I|}=\chi$.
There are endomorphisms $P_i$ of $W$, $i\in I$, such that
\begin{enumerate}
\item each $P_S:W\to W^S$, $w\mapsto(P_i w)_{i\in S}$,
is an isomorphism,
\item the subspaces $P_S^{-1}F_S$, $S\in\mathcal S$, form a
direct sum inside $W$.
\end{enumerate}
\end{lem}
\begin{proof}
Construct a subspace $H\subseteq W^I$. List all pairs
$(S,u)$ with $S\in\mathcal S$, $u\in W^S$ in order type $\chi$.
At a step let $H_0$ be the span of the vectors already added.
Coordinate restriction from $H_0$ to each of the products $W^S$
will be injective. Skip the pair if $u$ is already in the image
under restriction to $S$. Otherwise adjoin a vector $h$ with
$h|S=u$ and choose its coordinates outside $S$ linearly independent
modulo the span of all coordinates of all previous vectors and of
$u$. Call $S$ the type of $h$.

For the dimension check, $\chi^{|I|}=\chi$ implies
$\chi\ge 2^{|I|}>|I|$. At a step $\xi<\chi$ the span excluded
has dimension at most $(|\xi|+1)|I|<\chi$, including for singular
$\chi$. Thus there are enough fresh independent coordinates.
Restriction to $S$ remains injective by the choice of $u$. For
$S'\ne S$ the infinitely many coordinates in $S'\setminus S$
ensure that $h|S'$ plus any restriction of an earlier element has
infinite rank. In particular restriction to $S'$ stays injective.
Unions at limit stages preserve these assertions for the span.

All restrictions from the final $H$ are isomorphisms, by the list.
The vectors added form an ordered basis. If a nonzero $v\in H$ has
finite-rank restriction to $S$, the last basis vector in its finite
expansion has type $S$, by the infinite-rank assertion. In a finite
relation among nonzero vectors with finite-rank restrictions to
distinct $S$, the latest of these last basis vectors therefore
cannot cancel. This proves directness. Choose an identification
$W\cong H$ using $\dim H=\chi$ and take $P_i$ to be its coordinate
maps.
\end{proof}

\begin{cor}\label{freeop}
For each $S\in\mathcal S$ take an independent family
$(u_{S,a})_a$ in $k^S$. Arbitrary endomorphisms $T_{S,a}$ of $W$
can be simultaneously prescribed in the form
\begin{equation}\label{template}
           T P_S^{-1}((u_{S,a}(i)w)_{i\in S})=T_{S,a}(w)
\end{equation}
using one endomorphism $T$ of $W$. One can also prescribe that
$T$ vanish on the entire space $P_S^{-1}F_S$ for any $S$ where
no other prescription is made.
\end{cor}
\begin{proof}
The tuples with a fixed pattern $u_{S,a}$ have finite rank.
For one $S$ independence gives a direct sum over $a$, by applying
linear functionals as in Proposition~\ref{smallinc}. Lemma~\ref{gen} gives
directness across different $S$. Extend the resulting map linearly.
\end{proof}

\subsection{Binary lists without coherent pairs}\label{lists}
A regular uncountable cardinal $\delta$ is \emph{subtle} if for every
club $C\subseteq\delta$ and every list $d_\xi\subseteq\xi$,
$\xi<\delta$, there exist $\xi<\zeta$ in $C$ with
$d_\xi=d_\zeta\cap\xi$ \cite{BL}. We will use lists indexed by
infinite cardinals. Identify binary functions with subsets.
In this section a list $(g_\mu:\mu\in J)$ has no coherent pair if
$g_\mu\in 2^\mu$ and
\begin{equation}\label{nc}
                 g_\nu\res\mu\ne g_\mu\qquad(\mu<\nu\text{ in }J).
\end{equation}

\begin{lem}\label{list}
If $\lambda$ is infinite and no subtle cardinal is at most $\lambda$,
there is such a list on all infinite cardinals $\mu<\lambda$.
\end{lem}
\begin{proof}
Use induction on $\lambda$. At a successor cardinal append one new
entry with a separate binary tag distinguishing it from all earlier
ones. For $\lambda=\aleph_0$ the list is empty. We may combine a
finite number of binary functions into one, using a fixed coding of
pairs respecting all infinite initial ordinals. For instance order
pairs first by maximum and then lexicographically, and take their
ordinal ranks. The ranks restricted to pairs below any infinite
cardinal $\mu$ give a bijection onto $\mu$.

At a singular limit cardinal $\lambda$ put $\rho=\cf(\lambda)$.
Separate the initial part below $\rho$ by a tag. Partition the
remaining cardinals into $\rho$ bounded intervals and use induction
on each. Give the intervals distinct tags coded by positions below
$\rho$, which are available at every index in these intervals.
This handles comparisons across intervals.

At a regular uncountable limit cardinal, failure of subtleness
gives a list without a coherent pair on a club. Intersect with the
club of infinite cardinals below $\lambda$ to get a club $C$ of
cardinals and labels $d_\gamma$ for $\gamma\in C$. Give the part
below $\min C$ a separate tag and use induction there. On each
interval $[\gamma,\gamma')$ between successive members of $C$
use a list given by induction below $\gamma'$ as one component.
As a second component at $\mu\in[\gamma,\gamma')$ use $d_\gamma$
extended by zeros to $\mu$. Entries in different intervals already
disagree on the smaller left endpoint by the club list. Closedness
of $C$ ensures the intervals cover the remaining indices.
\end{proof}

For a list as in Lemma~\ref{list} associate to its entry $g=g_\mu$
at the cardinal $\mu$ the set
\begin{equation}\label{graph}
  S(\mu,g)=\{(i,g(i),m): i<\mu,\ m<\omega\}.
\end{equation}
Any two distinct such sets satisfy \eqref{diff}. For unequal lengths
there is already a disagreement below the shorter length, and the
last coordinate repeats it infinitely often.

For each such $S=S(\mu,g)$ of size $\mu$ there are $2^\mu$
binary patterns independent over $k$. Index positions by pairs
$(a,b)$ with $a\subset\mu$ finite and $b\subseteq a$. To
$D\subseteq\mu$ assign the characteristic function of
$\{(a,b):D\cap a=b\}$. For finitely many distinct $D$ choose $a$
separating them and vary $b$.

\subsection{The translation}

Here we use the following convention about linear systems. A
calculation of an operator on a given input is described by new
variables, equations on those variables and the input, and one
output expression. For the interpretations under discussion,
all the new variables must be uniquely determined for every fixed
input and \emph{arbitrary} right-hand sides of the new equations.
With zero right-hand sides the output is the desired operator
applied to the input.

\begin{lem}[Substitution]\label{block}
Replacing each occurrence of an operator by such a calculation with
fresh variables preserves and reflects invertibility of a system.
An unsolvable right-hand side stays unsolvable with all added
right-hand sides zero. One may use well-founded nested calculations.
\end{lem}
\begin{proof}
With fixed old variables, arbitrary auxiliary right-hand sides
uniquely determine all new variables. By linearity the output is
the desired value plus a constant depending only on the auxiliary
right-hand sides. Subtract the finitely many resulting corrections
in each old row. This reduces the problem to the original system.
Taking zero auxiliary right-hand sides proves the converse.

For nesting, suppose this convention has been verified for all
earlier calculations used in a new block. Eliminate their
variables with the variables of the new block held fixed. This
changes only its right-hand sides by known constants, giving
existence and uniqueness for the entire block. This argument is
induction on a well-founded tree, without any requirement that
the depths be uniformly finite. In a tree where each node has at
most $\lambda$ immediate descendants, $\lambda$ infinite, at most
$\lambda$ nodes occur since every node is reached by a finite path.
\end{proof}

\begin{prop}\label{alphabet}
If no subtle cardinal is at most the infinite cardinal $\lambda$, systems over $\lambda$
letters can be translated into systems over a countable alphabet.
Systems of size at most $\lambda$ stay of size at most $\lambda$.
The translation is independent of the interpretation. For every
space of dimension $2^\lambda$ and every assignment of the original
letters there is one interpretation of the countable alphabet for
which Lemma~\ref{block} applies to all these systems simultaneously.
\end{prop}
\begin{proof}
For $\lambda=\aleph_0$ nothing is needed. Otherwise fix a list as
in Lemma~\ref{list} and abbreviate $S(\mu,g_\mu)$ by $S_\mu$.
Use $I=\lambda\times2\times\omega$. Lemma~\ref{gen} applies to
$\{S_\mu:\aleph_0\le\mu<\lambda,\ \mu\text{ a cardinal}\}$
with $\chi=2^\lambda$. Its maps are denoted $P_{i,b,m}$.
The basic alphabet consists of $P_{i,b,m}$ for $i<\omega$ and
one more operator $T$. Initially these are just formal letters.

Index the desired operators by ordinals $i<\lambda$. We may take
the first countably many as additional basic letters. At step
$\mu$ we shall express both
\begin{itemize}
\item the desired operators of indices $\mu\le i<\mu^+$,
\item all the projection letters $P_{i,b,m}$ of those same indices.
\end{itemize}
There are at most $\mu^+\le 2^\mu$ requests at this step.
Assign different independent binary patterns $u$ on $S_\mu$
to these requests. To apply a requested operator to $x$ introduce
one variable $z$, the rows
\begin{equation}\label{simple}
                P_j(z)-u(j)x\qquad (j\in S_\mu)
\end{equation}
and the output $T(z)$. Here $j=(i,b,m)$ and $P_j=P_{i,b,m}$.
In these rows the index $i$ is strictly less than $\mu$, so every
nonbasic $P_j$ can be expanded by an earlier calculation.
This is a well-founded recursion. The formal translation uses
only the list and the patterns.

To interpret it, first fix all $P_j$ as in Lemma~\ref{gen}, then
prescribe $T$ by Corollary~\ref{freeop}. For requests for projections
prescribe the corresponding already chosen $P_j$, and for the
remaining requests prescribe the original given operators.
This simultaneous assignment avoids any circular choice of
endomorphisms. The invertibility of each $P_{S_\mu}$ gives unique
solutions to \eqref{simple} with arbitrary right-hand sides.
Equation \eqref{template} gives the required output. Lemma~\ref{block}
proves the substitution and size claims.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{B}]
The case $\lambda\le\mathfrak c$ follows from
Proposition~\ref{smallinc} and Lemma~\ref{tocount}. Otherwise take
$J_0$ of size $\lambda$ in Lemma~\ref{inj}. Regard the expressions
in \eqref{ev}, for each $g$, as one formal system on $\lambda$
letters. Its sole original variable and all its rows are retained
in the translation from Proposition~\ref{alphabet}. In particular
the translated system has nonempty sets of rows and variables.
For each $f$ the space $W_f$ has dimension $2^\lambda$, so there
is a single interpretation on $W_f$ testing all the translated
systems as required. Lemma~\ref{real} gives \eqref{incidence}
for $2^\lambda$ indices, with source sizes at most $\lambda$.
Apply Lemma~\ref{tocount}.
\end{proof}

\begin{cor}\label{proper}
If there is a set of spectra representing all cohomological
Bousfield classes, there is a subtle cardinal.
The same is true if there is a set of spectra representing all
principal localizing subcategories.
\end{cor}
\begin{proof}
Otherwise Theorem~\ref{B} applies to every infinite $\lambda$.
Take $\lambda$ at least the size of the alleged representing set.
\end{proof}

This implication supplies a necessary large-cardinal condition
for a uniform set of representatives. It gives no converse.

\section{Infinite wedges of a coefficient}\label{wedge}
Here $E$ is an arbitrary spectrum. Put $\Tt=\mathbb R/\Z$, write
$DG=\Hom_{\Z}(G,\Tt)$ for an abelian group $G$ and let $\cD E$
be as in Theorem~\ref{ma}. This character dual exists by Brown
representability, since $\Tt$ is injective and character groups
take sums to products. Write $\wed E U=\bigvee_{u\in U}E$.
We first show how finite spectra present the equations for
acyclicity. Countably many copies of $E$ then force the inverse
of each matrix of equations to have finite rows.

\subsection{Presentations by finite spectra}
Fix a countable skeleton $\Fin$ of finite spectra, including all shifts
up to isomorphism. Its set of morphisms is countable. Write
$h_X(F)=[F,X]$ and $\G=\operatorname{Add}(\Fin^{\mathrm{op}},\mathrm{Ab})$.
The total size of $h_X$, with $\aleph_0$ added, equals
$\aleph_0+|\pi_*X|$ by the construction of finite spectra from spheres.
We denote this cardinal by $\|X\|$.

\begin{lem}[Presentation with size control]\label{presentation}
For every $X$ there is a cofibre sequence
\begin{equation}\label{matrix}
       Q=\bigvee_{j\in J}Q_j\xrightarrow{f}
       P=\bigvee_{i\in I}P_i\longrightarrow X\longrightarrow\Sigma Q
\end{equation}
where $P_i,Q_j$ are finite, $|I|,|J|\le\|X\|$, and $h_f$ is
monic. The map on any finite subwedge of $Q$ is a split monomorphism
into a finite subwedge of $P$ containing its support.
\end{lem}
\begin{proof}
The functors $h_X$ are flat, and every flat in $\G$ has projective
dimension at most one \cite[Propositions 4.6 and 4.8]{CS}. For clarity,
a countable flat is a sequential colimit of representables and has a
telescope resolution. A general flat is filtered by countable flats,
by taking pure closures and passing to quotients. The bound on
projective dimension follows by the Eklof lemma and dimension shifting.

Take an epimorphism from a sum of at most $\|X\|$ representables onto
$h_X$. Its kernel is projective and has size at most $\|X\|$.
A free functor $W$ of this size has that kernel as a summand. Adding the
identity of $W^{(\omega)}$ to the presentation makes both terms free,
since $W^{(\omega)}$ absorbs the kernel. Maps from a wedge of finite
spectra are detected and realized by restricted Yoneda. This realizes
the differential as $f$, and gives a map from its cofibre to $X$
inducing an isomorphism on $h$. Indeed the composite $Q\to P\to X$
is zero, and $h_f$ remains monic after any shift.

For a finite subwedge the restricted map has finite support by
compactness. Its connecting morphism is invisible to $h$, and its source
is finite. The connecting morphism is therefore zero, giving the splitting.
\end{proof}

For any integer $n$ we obtain a homomorphism
\begin{equation}\label{Aop}
 A_n:\prod_{i\in I}[P_i,\Sigma^nE]\longrightarrow
              \prod_{j\in J}[Q_j,\Sigma^nE],\qquad
 (A_nx)_j=\sum_i x_i f_{ij}.
\end{equation}
Every row is finite. The long exact sequence of \eqref{matrix} says
that $X\in\Ac(E)$ precisely when every $A_n$ is bijective. A
homomorphism between such products will be called row-finite if each
output factors through a finite subproduct. This is equivalent to
continuity when every factor is discrete.

\subsection{Inverting the matrices}
\begin{lem}[Reconstruction from a countable sum]\label{recon}
Let $A:\prod_i G_i\to\prod_j H_j$ be row-finite and bijective.
Use the same entries to define $A[U]$ on the products of the direct
sums $G_i^{(U)}$ and $H_j^{(U)}$. The following are equivalent.
\begin{enumerate}
\item $A[\omega]$ is surjective.
\item $A^{-1}$ is row-finite.
\item $A[U]$ is bijective for every set $U$.
\end{enumerate}
\end{lem}
\begin{proof}
Put $B=A^{-1}$ and $b_{ij}=\operatorname{pr}_i B\iota_j$ for
the coordinate inclusion $\iota_j$. If the $i$th row has infinitely
many nonzero entries, choose distinct $j_m$ and $v_m\in H_{j_m}$
with $b_{i j_m}(v_m)\ne0$. At coordinate $j_m$ put $v_m$ in slot
$m$ of the direct sum, with all other slots zero. This is a legitimate
right-hand side for $A[\omega]$. The $m$th slot of any solution must be
$B\iota_{j_m}(v_m)$. Its $i$th coordinate is nonzero for all $m$,
contrary to finite support at $i$.

Thus $B_0=(b_{ij})$ defines a row-finite operator. On vectors of finite
support $A B_0$ agrees with the identity. Both are row-finite, so they
agree everywhere. Injectivity of $A$ now gives $B=B_0$. Finally a
row-finite inverse acts on direct sums of every multiplicity and the
identities can be checked in each slot.
\end{proof}

\begin{lem}[Dual test]\label{dualtest}
For the presentation \eqref{matrix}, $X\sm\cD E\eq0$ if and only if
every $A_n$ is bijective with row-finite inverse.
\end{lem}
\begin{proof}
Fix $n$, abbreviate the factors in \eqref{Aop} by $G_i,H_j$, and
put $A=A_n$. Dualizing its entries and transposing gives
\[
 A^\vee:\bigoplus_j DH_j\longrightarrow\bigoplus_i DG_i .
\]
For finite $P_i$, Spanier--Whitehead duality gives a natural identification
\[
 \pi_n(P_i\sm\cD E)
   =[\Sigma^n P_i^\vee,\cD E]
   =D\pi_0(\Sigma^n P_i^\vee\sm E)
   =D[P_i,\Sigma^n E].
\]
Here $P_i^\vee$ denotes the finite dual. Hence $A^\vee$ is the map on
$\pi_n$ after smashing $f$ with $\cD E$. A row-finite inverse for $A$
dualizes entry by entry to an inverse for $A^\vee$.

Conversely, suppose $A^\vee$ is onto. For finite $S\subset J$ set
\[
 R_{i,S}=\{x_i:(Ax)_j=0\text{ for all }j\in S\}\le G_i .
\]
Any character of $G_i$, viewed in the $i$th summand, comes from
finitely many $DH_j$. It therefore vanishes on some $R_{i,S}$.
For fixed $i$ there are only countably many different subgroups
$R_{i,S}$. Indeed they are defined by finite systems involving finite
spectra and maps between them, with one distinguished variable.
Relabelling the finitely many variables leaves countably many choices.

Give $DG_i$ the compact Hausdorff topology inherited from $\Tt^{G_i}$.
The annihilators of these subgroups form a countable closed cover,
directed under inclusion. By the Baire category theorem one annihilator
has interior, so it is open and of finite index. Choose one member of
the cover for each of finitely many coset representatives and take a
common upper bound, including the open subgroup. Thus some annihilator
is all of $DG_i$. Characters separate points, so
\begin{equation}\label{finiteobs}
                 R_{i,S_i}=0\qquad\text{for a finite }S_i.
\end{equation}
This proves injectivity and finite determination of any solution.

For existence, every finite subsystem with arbitrary prescribed right-hand
side has a solution by the splitting in Lemma~\ref{presentation}. For
a right-hand side $y$ define $x_i$ by solving just the equations in
$S_i$. Equation~\eqref{finiteobs} gives independence of the choice.
For row $j$, solve simultaneously that row and the sets $S_i$ for the
finitely many variables occurring in it. The solution agrees with the
chosen values there. Hence $(Ax)_j=y_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ma}]
Compactness identifies the matrices for $\wed E U$ with $A_n[U]$.
When $U$ is infinite, one copy and countably many copies are retracts.
Thus acyclicity for $\wed E U$ implies bijectivity of $A_n$ and
$A_n[\omega]$. Lemmas~\ref{recon} and~\ref{dualtest} give the two
implications. The equality for all cofibres identifies the equivalences
of both theories. For spaces use the suspension spectrum of the pointed
homotopy cofibre, adjoining basepoints first in the unpointed convention.
The asserted localizations follow from homological localization
\cite{Bo,BoS}.

For the generation bound, start with any countable selection of variables
and equations. Enlarge it successively by the finite supports in the
corresponding rows of $A_n$ and $A_n^{-1}$ for every $n$, and by the
supports of $f$ itself. After $\omega$ steps the restricted matrices are
mutual inverses. The cofibres of these countable restrictions are acyclic,
and their filtered homotopy colimit is $X$. To implement the diagram,
choose each $Q_j\to P$ once through its chosen finite subwedge, and use
the same representative at every stage. Wedges are the filtered colimits
of these subwedges, and cofibres commute with colimits in spectra.
A localizing subcategory is closed under such homotopy colimits.
\end{proof}

\begin{rem}[The rational part]\label{rat}
Take $E=H\Z$ and $X=H\Q$. The dual defined with $\Q/\Z$ is $H(\Q/\Z)$
and is killed by rationalization. Yet $X$ is not $H\Z$-cohomologically
acyclic. For instance $[H\Q,\Sigma H\Z]$ contains the nonzero ordinary
extension group $\Ext^1_{\Z}(\Q,\Z)$, by the identification of degree-one
extensions in the heart of the standard $t$-structure. With $\Tt$ the
rational contribution is retained. The topology on $DG$ was used only
for the Baire argument. Its elements are all abstract characters of $G$.
\end{rem}

\begin{cor}[Phantom maps]\label{phantom}
Whenever $\Ac(E)$ is not homological there is some $X\in\Ac(E)$,
an integer $j$ and a nonzero map
\[
             X\longrightarrow \Sigma^j\left(\bigvee_{n<\omega} E\right)
\]
whose composite with every coordinate projection is zero and
whose restriction along every map from a finite spectrum is zero.
For the coefficient in Theorem~\ref{A} one can take the specific
countable $X$ of that theorem.
\end{cor}
\begin{proof}
Since $E$ is a retract of $\wed E{\omega}$, we have
$\Ac(\wed E\omega)\subseteq\Ac(E)$. The inclusion is strict by
Theorem~\ref{ma}, since the smaller class is homological. Choose
$X$ in the difference. In Theorem~\ref{A}, $Y$ is outside both
classes and the homological one cannot distinguish $X$ from $Y$.
Thus the $X$ of that theorem is in the difference as well.

For such an $X$ take a nonzero map in a witnessing degree. Every component vanishes
because $X\in\Ac(E)$. A composite from a finite spectrum factors
through a finite subwedge by compactness, where vanishing of the
components implies vanishing of the map.
\end{proof}

\section{Open questions}
\begin{ques}[The first subtle cardinal]
Suppose $\delta$ is the least subtle cardinal. Are there $2^{2^\delta}$
distinct restrictions of cohomological classes to spectra of size
at most $\delta$?
\end{ques}
The list used in Section~\ref{encode} cannot exist at $\delta$.
The infinite cardinals below $\delta$ form a club, so subtleness
would give a coherent pair on that club.

\begin{ques}[A set of representatives]
Is it consistent with $\ZFC$ that there is a set $\mathcal E$ of
spectra such that every $\Ac(E)$ equals $\Ac(F)$ for some
$F\in\mathcal E$?
\end{ques}
Corollary~\ref{proper} gives a necessary large-cardinal condition.
The count at a single cardinal, even if maximal, gives no uniform
bound on representatives.

\end{document}